\pdfoutput=1

\documentclass[11pt,letterpaper]{article}
\usepackage{researchpreprint}
\RequirePackage{amsmath,amssymb,graphicx,booktabs,microtype,xcolor}
\newcommand{\preprinttitle}[3]{%
  \begingroup\centering
  {\LARGE\rmfamily\bfseries\color{ResearchInk}#1\par}
  \vspace{6pt}{\large #2\par}
  \vspace{2pt}{\small #3\par}
  \vspace{6pt}
  \endgroup}
\usepackage{mathtools,amsthm,array,tabularx}

\hypersetup{
  pdftitle={Beyond Submodularity: Simultaneous Saturation, Continuation Charges, and Joint Residual Barriers for Linear-Size Boolean DAGs},
  pdfauthor={Zachary A. Hampton and Bilal Khan},
  pdfsubject={Unconditional limitations on methods for Boolean circuit lower bounds},
  pdfkeywords={circuit complexity, submodular measures, Boolean circuits, residual functions, matrix rigidity}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\F}{\mathbb F_2}
\newcommand{\E}{\mathbb E}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\cost}{\operatorname{cost}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\card}[1]{\left|#1\right|}
\newcommand{\parts}{\mathcal P}
\newcommand{\NEXP}{\mathsf{NEXP}}
\newcommand{\Ppoly}{\mathsf{P/poly}}
\newcommand{\decl}[1]{{\small\nolinkurl{#1}}}
\newcommand{\release}{\url{https://github.com/Zollicoff/public-cs-math-results/tree/main/SharedDAG_Barriers}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\begingroup\urlstyle{rm}\nolinkurl{doi:#1}\endgroup}}
\allowdisplaybreaks[2]

\begin{document}

\preprinttitle{Beyond Submodularity: Simultaneous Saturation, Continuation
Charges, and Joint Residual Barriers for Linear-Size Boolean DAGs}
{Zachary A. Hampton and Bilal Khan}
{School of Computer Science and Engineering, California State University, San Bernardino\\
\{Zachary.Hampton, Bilal.Khan\}@csusb.edu}

\begin{abstract}
A shared Boolean circuit can implement many different truth tables after
some inputs are fixed. We study what lower bounds can be certified from
this behavior. If revealing a selector is charged once across all current
cases, the largest monotone potential on sets of wires equals minimum
circuit cost with additional multi-output lookup gates. We give sharp
bounds on the maximum certified value and recover Razborov's submodular
bound by stable sorting of truth-table rows.
For every input partition, one linear-size, logarithmic-depth circuit
simultaneously realizes at least $1/259$ of the maximum residual count
on every block and attains the maximum outside at most three block
sizes. For fixed $r$, a circuit of the same asymptotic size and depth
captures a constant fraction of any nonnegative weighting of conjunctions
of at most $r$ residual tests on overlapping sets. For its exposed affine
tables, three minima are simultaneously $\Theta_r(n/d)$ throughout
$8\le d\le\eta_r n$. They are the number of shared summary bits with
arbitrary nonlinear decoding and $d$ fixed local inputs per output,
the binary rank after at most $d$ edits per row, and the number of wire
deletions leaving at most $d$ original input ancestors per table output.
These limitations on proof methods give no superlinear circuit lower bound.
This work relied extensively on AI assistance under human direction.
\end{abstract}

\section{What can be charged to a shared gate?}\label{sec:intro}

A multiplexer with $k$ address bits and $2^k$ data bits has a linear-size
circuit. Fixing the data can leave \emph{any} Boolean function of the
address bits. Thus all $2^{2^k}$ residual functions coexist in one small
circuit. Can many blocks of inputs enjoy this freedom together? Can a
charge for specific truth tables, or for their simultaneous occurrence
on overlapping sets, detect the cost of sharing? We give quantitative
answers for three classes of charges.

We use directed acyclic graphs (DAGs) with binary AND and OR gates,
unary NOT gates, and arbitrary fan-out. Inputs and constants are free.
Write $C(f)$ for the minimum number of gates computing $f$. We count
each gate once, including gates whose outputs feed many successors.
No depth bound enters $C(f)$. A parity of two bits costs a constant
number of gates by $(x\lor y)\land\neg(x\land y)$. Depth counts gates on
a longest path. All constructions are nonuniform. We write $[n]=
\{1,\ldots,n\}$, take $\log$ to base two and use $\ln$ for natural
logarithms.

\paragraph{Main results.}
First, consider a proof by induction along the DAG. A potential may use
all wires available so far. Suppose that to bound a further increment
one can split the truth table into cases and pay a single price for a
selector across all cases. Theorems~\ref{thm:largest} and~\ref{thm:sharp}
identify the optimal potential and its worst-case value. The price per
revealed wire determines whether the method has a linear ceiling. The
rule admits strictly non-submodular potentials on wire sets.
Section~\ref{sec:sorting} also derives the classical submodular bound on
\emph{row} sets from a stable sorting inequality.

Second, for any partition of the inputs, Theorem~\ref{thm:saturation}
uses prefix parities and one multiplexer to attain at least $1/259$ of
every block's maximum count simultaneously. It attains the maximum
outside at most three block sizes.

Third, we allow nonnegative weights on specific tests, including
conjunctions on overlapping sets. Theorem~\ref{thm:joint} captures a
constant fraction of the entire weight using a shared affine table
and a binary address map in each of a bounded number of branches.
The same witness has sharp tradeoffs for three measures of its exposed
table outputs. Corollary~\ref{cor:weights} gives the resulting limitation
on additive continuation charges. Appendix~\ref{sec:ensemble} gives
a separate elementary proof for partitions with an explicit fraction.

\paragraph{Context and scope.}
For background on Boolean circuit complexity see \citet{jukna2012}.
The explicit linear lower bounds of \citet{find2016} and
\citet{liyang2022} provide context for the question of superlinear
growth. We isolate extra assumptions on a lower-bound argument.
In particular, gate elimination need not satisfy our selector rule.
The estimate of \citet{razborov1992} motivates the first assumption.
Our limitations are unconditional and use neither a constructivity
test nor a largeness requirement of the type studied in natural proofs
\citep{razborovrudich1997}. Graph decomposition and matrix rigidity
motivate the last set of questions
\citep{valiant1977,almanwilliams2017,golovnev2021}. We count the
original inputs that can still reach specified outputs after deletions.
Bounding the depth of all remaining components would be a different task.

\paragraph{Proved limitation.}
The conclusions concern the specified score classes. We prove no
superlinear circuit lower bound for an explicit function and no
separation $\NEXP\not\subseteq\Ppoly$. Such a separation would require
a single language $L\in\NEXP$ satisfying
\[
  \forall k\ge1\ \forall n_0\ \exists n\ge n_0
  \qquad C(\mathbf 1_L|_{\{0,1\}^n})>n^k .
\]
The witnesses below depend on the prices, partition or weights at the
given length. Section~\ref{sec:lean} distinguishes the finite arguments
checked in Lean from the steps proved here in prose.

\section{A single charge across all cases}\label{sec:selectors}

Fix $n\ge2$. Let $U=\{0,1\}^n$ and identify a wire with the subset
of rows on which it is true. Write $X$ for the set of the $n$ inputs
and both constants. A joint potential $p$ is an inclusion-monotone real
function of sets $W\supseteq X$, with $p(X)=0$. An ordinary gate has
price $u>0$. We require
\begin{equation}\label{eq:step}
 p(W\cup\{g\})-p(W)\le u
\end{equation}
whenever $g$ is an ordinary gate on wires in $W$. Thus
$p(X\cup\{f\})\le uC(f)$ by induction in topological order. Even the
minimum ordinary cost of computing all of $W$ obeys this rule.

\begin{lemma}[Containing histories]\label{lem:history}
Let a nonnegative score on ordinary gate histories start at zero and
increase by at most $u$ per appended gate. Its infimum over histories
containing all of $W$ defines a joint potential obeying
\eqref{eq:step}. A lower guarantee for a target survives if it holds on
every history containing that target.
\end{lemma}
\begin{proof}
Finite truth tables have disjunctive normal forms, so the set of such
histories is nonempty. The empty history suffices for $X$, and requiring
additional wires can only increase the infimum. Every eligible history
permits appending $g$. Taking infima of the corresponding step bounds
gives \eqref{eq:step}. A common lower bound passes to the infimum.
\end{proof}

A guarantee just at production suffices for scores monotone under
extension, by truncation. Without that hypothesis consider the
unit-price score equal to one exactly when the last gate computes
$x_1\land x_2$. Appending its negation erases the score even though
the conjunction remains available. The lemma transfers the ordinary
step rule. The following additional property needs its own justification.

\subsection{Selectors and the optimal cost}

Fix a nonempty menu $\mathcal A\subseteq[n]$ of widths with positive
real prices $b(r)$, and an output cap $M\in\{1,2,\ldots\}\cup\{\infty\}$.
A width prices a reveal of \emph{up to} that many wires. We use widths
capped at $n$, since the inputs separate all rows. Set
\[
 B(d)=\min_{\substack{r_j\in\mathcal A\\\sum_j r_j\ge d}}
                    \sum_j b(r_j),
 \qquad q=\min_{r\in\mathcal A}\frac{b(r)}r .
\]
Repetitions and overcoverage are allowed, and the empty list gives
$B(0)=0$. A minimizer exists since a positive minimum price bounds
the length of any list cheaper than a given cover. Concatenation gives
subadditivity and the cover definition gives monotonicity. Repeating a
width $r_*$ attaining $q$ gives
\begin{equation}\label{eq:price}
 B(d)\ge dq,\qquad B(n)\le \ceil{n/r_*}r_*q\le 2nq.
\end{equation}

For an ordered partition $\parts$ of $U$, let $\parts\mid H$ split
each cell by the joint values on a list of available wires $H$.
Order the pieces lexicographically with ones first and drop empty
pieces. Revealing the empty list changes nothing.

\begin{definition}[Single charge]\label{def:single}
For every $W$ and every finite bundle $T$ of at most $M$ targets,
there must exist a real score $R=R_{W,T}$ on ordered partitions with
\begin{align}
 R((U))&\ge p(W\cup T)-p(W),\label{eq:root}\\
 R(\parts)&\le0
   &&\text{if every target is constant on each cell},\label{eq:term}\\
 R(\parts)-R(\parts\mid H)&\le b(r)
   &&(r\in\mathcal A,\ H\subseteq W,\ |H|\le r).\label{eq:split}
\end{align}
The split bound holds for any listing of $H$. An admissible potential
satisfies both this condition and \eqref{eq:step}.
\end{definition}

In \eqref{eq:split} one pays once for a common split across all cells,
regardless of the number of cells. Scores need not be nonnegative or
decompose over cells. Subsequent selectors may depend on the partition
already obtained. They may themselves be nonlinear wires.

Add a lookup gate of arity $d$ for each $1\le d\le n$. It returns up
to $M$ arbitrary Boolean functions of its $d$ operands, all for the one
price $B(d)$. Let $\cost(W)$ denote the least total price of an augmented
DAG producing every wire in $W$. All outputs may be reused. This is a
minimum even for real prices and unlimited output count. Delete duplicate
and unused exits, retaining only new functions at each gate, and delete
gates with no new exit. Only finitely many different truth tables can
then be added, and there are finitely many reduced choices at each step.

\begin{theorem}[Optimal joint potential]\label{thm:largest}
The pointwise largest admissible joint potential is $\cost(W)$.
Equivalently, for a joint potential satisfying \eqref{eq:step}, the
single-charge condition is exactly the step bound $B(d)$ for every
lookup gate.
\end{theorem}
\begin{proof}
Take a lookup on $d$ wires in $W$ with output bundle $T$. Cover the
operands by blocks realizing $B(d)$, assigning each operand to a
block within its capacity. At the end all outputs are constant in each
cell. Telescoping \eqref{eq:split} from \eqref{eq:root} to
\eqref{eq:term} bounds the increment by $B(d)$. Induction along an
augmented DAG now bounds $p(W)$ by $\cost(W)$.

Conversely, suppose the lookup step bounds hold. Within each cell of
$\parts$, call $J\subseteq W$ determining if two rows agreeing on $J$
agree on $T$. Use the same $J$ for all cells and define
\[
 R(\parts)=\min\{B(|J|): |J|\le n,\ J\subseteq W,\enspace
              J\text{ is determining in every cell of }\parts\}.
\]
The input list always works. At the root, a nonempty determining $J$
implements $T$ by one lookup, completing its truth tables arbitrarily
on unrealized arguments. An empty $J$ suffices only for constants,
which are free. This proves \eqref{eq:root}. The empty list also gives
\eqref{eq:term}. An optimal $J$ after a split gives the determining
set $J\cup H$ before the split. If its size exceeds $n$, take the
inputs instead. In either case a cover for $J$ followed by width $r$
covers the required size, giving \eqref{eq:split}.
Finally, minimum augmented cost is monotone, vanishes on $X$, and
satisfies each step bound by appending the gate. It is therefore
admissible and attains the pointwise bound.
\end{proof}

\subsection{A non-submodular potential on sets of wires}

Call an input essential to a wire if changing that input alone can
change the wire. Form a graph on $[n]$ by joining any two variables
essential to a common member of $W$. Let $a(W)$ be the number of
components including isolates and $t(W)=n-a(W)$.

\begin{proposition}\label{prop:square}
The joint potential
\[
 p_{\rm sq}(W)=\frac{t(W)^2\min(q,u)}{2(n-1)}
\]
is admissible. For $n\ge3$ it violates submodularity on the ground
set of wires. It assigns $(n-1)\min(q,u)/2$ to $X$ enlarged by the
conjunction of all inputs.
\end{proposition}
\begin{proof}
Adding wires can only join components, and $t(X)=0$. All essential
variables of one operand lie in a single component if there are any.
A variable inessential to every operand remains inessential to each
output, as one sees by flipping it. Thus an ordinary gate increases
$t$ by at most one, and a whole lookup on $d$ operands joins at most
$d$ components. For $0\le t<t'\le n-1$,
\[
 \frac{(t')^2-t^2}{2(n-1)}\le t'-t .
\]
The respective increments are at most $u$ and $dq\le B(d)$, so
Theorem~\ref{thm:largest} applies. For
$W_1=X\cup\{x_1\land x_2\}$ and $W_2=X\cup\{x_2\land x_3\}$,
the ranks $t$ on the two sets, their intersection and their union
are $1,1,0,2$. Squaring gives $1+1<0+4$. The full conjunction connects
all vertices, proving the last assertion.
\end{proof}

The square matters here. The unsquared component rank is submodular
on wire sets, since each added clique merges weakly fewer components
when more edges are already present. An inequality about the AND and
OR of two single wires would instead concern a function of row sets.

\subsection{The sharp ceiling for certified values}

Write $S_u(n)=\max_f\cost(X\cup\{f\})$ and $S(n)=S_1(n)$.
All prices and the output cap may depend on $n$. Set $K_d=2^{n-d}$
and interpret $\ceil{K_d/M}=1$ for $M=\infty$.

\begin{theorem}[Certified ceiling]\label{thm:sharp}
Uniformly over all menus, positive prices and output caps,
\begin{equation}\label{eq:sharp}
 S_u(n)\asymp
 \min\left\{u\frac{2^n}{n},\
  \min_{1\le d\le n}
     \left[u(K_d-1)+B(d)\ceil{K_d/M}\right]\right\}.
\end{equation}
The implicit constants are absolute. In gate units, for an absolute
$c>0$,
\begin{equation}\label{eq:two}
 c\min\{nq,2^{n/2}\}\le S(n)\le 2nq.
\end{equation}
\end{theorem}
\begin{proof}
Divide all prices by $u$ and work with $u=1$. Fix an arity $d$.
Precompute indicators for the $K_d$ settings of the last $n-d$ inputs.
Share literal negations, and from each prefix indicator form both
extensions. The geometric sum of the level sizes is $O(K_d-1)$
for $K_d>1$. The $K_d$ restrictions on the first $d$ inputs take
$\ceil{K_d/M}$ lookups. Mask each restriction by its indicator and
OR the masked results. When $K_d=1$ use the lookup directly, with
zero selection cost.

For a construction using ordinary gates only, take
$d=\floor{\log n}-1$ for $n\ge4$. Compute all functions on $d$
inputs by ORs of minterm indicators, sharing those indicators.
This takes $O(2^d2^{2^d})=O(n2^{n/2})$ gates. Selecting among
the needed restrictions as above costs $O(2^n/n)$ since $2^d>n/4$.
The finitely many smaller lengths admit the same asymptotic bound
by truth-table expansion. These are the two upper bounds.

If $q\le1$, Proposition~\ref{prop:square} yields $S(n)\ge(n-1)q/2$.
The expression on the right of \eqref{eq:sharp} is at most
$B(n)\le2nq$ by $d=n$, which proves the required comparison.
Suppose then that $q\ge1$ and put $s=S(n)$. We have $s\ge1$
because some function is nonfree. Every function has a description
by a DAG of price at most $s$. Such a DAG uses at most $s$ gates
and $2s$ incoming ports, since $B(d)\ge d$. Remove unused lookup
outputs. Each surviving exit feeds at least one port or is the
answer, so at most $2s+1$ such exits remain. The total wire count
is at most $n+3s+3$.

For each gate list its type, arity, number of outputs and operand
indices in topological order. Include the gate count and answer
index. These $O(s)$ fields each take $O(n)$ bits by the ordinary
upper bound on $s$. With these fields known, the remaining lookup
tables can be read in order with known lengths. The menu and prices
are fixed externally for this count.

If no arity is affordable, there are only structural bits, so
$sn=\Omega(2^n)$ by counting the $2^{2^n}$ possible functions.
Otherwise let $D$ be the largest arity with $B(D)\le s$. At most
$(2s+1)2^D$ table bits are needed. Also $B(d+1)\le2B(d)$ for $d\ge1$
by doubling a cover. Thus $2^d/B(d)$ is nondecreasing, and for
finite $M$ the sum of the table lengths is at most
\[
 \sum_{\text{lookups }g} M2^{d_g}
 \le M\frac{2^D}{B(D)}\sum_g B(d_g)
 \le Ms\frac{2^D}{B(D)},
\]
where $d_g$ denotes the lookup arity and both sums run over lookups.
There are fewer than $2^{a+1}$ strings of length at most $a$. Hence
\[
 2^n=O\left(sn+s2^D\min\{1,M/B(D)\}\right).
\]
With unlimited outputs use only the first table estimate. Either
$s=\Omega(2^n/n)$ or
$s=\Omega(K_D\max\{1,B(D)/M\})$. In the second case
$B(D)\le s$ also pays for rounding up the number of bundles, since
$B(D)\ceil{K_D/M}\le B(D)+K_DB(D)/M$. This proves the lower
bound in \eqref{eq:sharp}, including the case $M=\infty$.

Finally $S(n)\le B(n)$ by one lookup. In \eqref{eq:sharp}, for
$d<n/2$ the term $K_d-1$ is $\Omega(2^{n/2})$, and for $d\ge n/2$
the price is at least $nq/2$. The ordinary term is
$\Omega(2^{n/2})$ as well. This proves \eqref{eq:two}.
\end{proof}

\begin{corollary}[Growth at unchanged lengths]\label{cor:growth}
For the certified values in gate units,
$S=O(n)$ exactly when $q=O(1)$, and $S=\omega(n)$ exactly when
$q\to\infty$. Moreover,
\begin{align*}
 \bigl(\forall k\ge1\ \exists^\infty n:\ S(n)>n^k\bigr)
 &\iff \bigl(\forall k\ge1\ \exists^\infty n:\ q(n)>n^k\bigr),\\
 \bigl(\forall k\ge1\ \forall^{\rm ev} n:\ S(n)>n^k\bigr)
 &\iff \bigl(\forall k\ge1\ \forall^{\rm ev} n:\ q(n)>n^k\bigr).
\end{align*}
Here $\forall^{\rm ev}$ means at every sufficiently large length,
with the threshold allowed to depend on $k$.
\end{corollary}
\begin{proof}
Divide \eqref{eq:two} by $n$ and use $2^{n/2}/n\to\infty$ for the
linear comparisons. For each fixed $k$, at all sufficiently large
$n$, $q(n)>n^k$ implies $S(n)>n^k$ by the lower bound. Conversely
$S(n)>n^{k+2}$ implies $q(n)>n^k$ by the upper bound. Each
implication uses the very same $n$. Intersecting a witness set with
a cofinite tail preserves infinitude, and two cofinite tails have
cofinite intersection. There is no intersection of two arbitrary
infinite sets.
\end{proof}

For a family attaining $S(n)$ the certified lower bounds transfer to
ordinary size in the forward direction. A converse about actual size
would fail. With the sole width $n$ priced at one, every nonfree
function has certificate exactly one. Among these tied maximizers
are functions of ordinary size $\Omega(2^n/n)$, by the structural
description count with no lookups. Selecting a maximizer separately
at each length gives no algorithm for its truth tables.

\section{Stable sorting and approximation}\label{sec:sorting}

\subsection{Variation of marginal weights}

We now work on subsets of the row set $U$. For any real set function
$v$ and any order $\pi$ of the rows, let $A_\pi(x)$ denote the strict
predecessors of $x$ and set
\[
 m_\pi(x)=v(A_\pi(x)\cup\{x\})-v(A_\pi(x)),\qquad
 s_\pi(F)=\sum_{x\in F}m_\pi(x).
\]
Let $R_F(\parts)$ be the maximum of $s_\pi(F)$ minus its minimum over
orders respecting the ordered cells of $\parts$. Define
\[
 \lambda(F)=v(F)+v(U\setminus F)-v(U)-v(\varnothing).
\]
At the root, putting $F$ first and last gives masses
$v(F)-v(\varnothing)$ and $v(U)-v(U\setminus F)$, so the range is
at least $\lambda(F)$. If $F$ is a union of cells, the mass of each
whole cell telescopes independently of its internal order. The range
then vanishes.

\begin{lemma}[Stable split]\label{lem:stable}
Stably move the rows of $h$ first in each cell, taking $\pi$ to $\pi'$.
Write $\Delta_x=m_{\pi'}(x)-m_\pi(x)$ and let
\[
 e_\pi(h)=\sum_{x\in h}(-\Delta_x)_+
            +\sum_{x\notin h}(\Delta_x)_+ ,
 \qquad y_+=\max(y,0).
\]
For every $F$,
\[
 R_F(\parts)-R_F(\parts\mid\{h\})
 \le 2\left(R_h((U))+\max_\pi e_\pi(h)\right),
\]
where the maximum is over orders respecting $\parts$.
\end{lemma}
\begin{proof}
The total mass equals $v(U)-v(\varnothing)$ in either order. The
total of the positive changes therefore equals the absolute total of
the negative changes. By splitting the positive sum inside and outside
$h$ it is exactly
\[
 \sum_{x\in U}(\Delta_x)_+
   =s_{\pi'}(h)-s_\pi(h)+e_\pi(h)
   \le R_h((U))+e_\pi(h).
\]
This bounds the change of mass of any $F$ in either direction.
Sort a maximizing order and a minimizing order. Both new orders respect
the refinement, so the difference of their masses lower bounds the new
range. Each endpoint can lose at most the displayed amount.
\end{proof}

One can sum these losses over successive reveals of a block. A common
bound on the loss for every target also holds for their maximum, by
following a maximizing target from before the split.

\begin{theorem}[Submodular bound of \citealp{razborov1992}]\label{thm:raz}
Suppose $v$ is nonnegative on $2^U$ and submodular, that is,
\[
 v(A\cap B)+v(A\cup B)\le v(A)+v(B).
\]
If both literals of each input have value at most one, then
$v(F)\le 2+4n$ for every $F\subseteq U$.
\end{theorem}
\begin{proof}
For $A\subseteq B$ and $x\notin B$, submodularity on $A\cup\{x\}$
and $B$ says the marginal at $A$ is at least the marginal at $B$.
A stable split retains the order inside each side and leaves all
earlier cells in place. It only removes predecessors of a row in $h$
and only adds predecessors of a row outside $h$. Thus $e_\pi(h)=0$.
At the root, putting $h$ first maximizes its mass and putting it last
minimizes it, by the same predecessor comparison. Hence
$R_h((U))=\lambda(h)$.

For input $h$, nonnegativity and the literal bounds give
$\lambda(h)\le2$. Complementary literals also give
$v(U)+v(\varnothing)\le2$ by submodularity. Splitting on the $n$
inputs yields singleton cells, so Lemma~\ref{lem:stable} gives
$R_F((U))\le4n$. Finally
\[
 v(F)\le\lambda(F)+v(U)+v(\varnothing)\le R_F((U))+2 .
\]
No gate step assumption on $v$ was used.
\end{proof}

\subsection{A sufficient condition using common exceptions}

Let $\mathcal D$ be a collection of approximating wires containing
$X$. Assign a nonnegative cost $\nu(E)$ to each exceptional set
$E\subseteq U$, with $\nu(\varnothing)=0$ and
$\nu(E\cup E')\le\nu(E)+\nu(E')$. Define $p(W)$ as the minimum cost
of one $E$ off which every wire of $W$ agrees with some member of
$\mathcal D$, possibly a different one for each wire.

\begin{proposition}\label{prop:approx}
Suppose every ordinary gate on approximators agrees with an
approximator off a set of cost at most $u$. Suppose also that for
each ordered partition, each common selector in $\mathcal D$ and
any pair of approximators per cell, the selected functions agree
cellwise with one approximator per cell outside a \emph{common} set
of cost at most $b(1)$. Then $p$ is admissible for width one and
$M=1$.
\end{proposition}
\begin{proof}
Monotonicity and the initial value follow from the feasible sets.
For an ordinary step take the union of the old exceptions with the
gate exceptions on the chosen approximators. Fix optimal exceptions
$E$ and approximators for $W$. For a target $f$ let $R(\parts)$ be
the least $\nu(J)$ such that on each cell outside $E\cup J$ one
approximator agrees with $f$. Allow $J$ to overlap $E$. The union
bound gives \eqref{eq:root}, and constants give \eqref{eq:term}.
For a split on $h\in W$ use the approximator of $h$ to select the
two child approximators, filling an absent child arbitrarily. Outside
$E$ the selector is correct. Adjoin the common selection exceptions
to the optimal $J$ for the children. Subadditivity gives
\eqref{eq:split}, without any need to subtract old exceptions.
\end{proof}

More generally, if a residual score starts at least at $L>0$ and
ends nonpositively after the inputs are revealed, every ordering
into $\ceil{n/r}$ successive blocks of width at most $r$ has a
split of loss at least $L/\ceil{n/r}$. Indeed the losses telescope
to at least $L$. For $1\le r\le n$ this forces loss per unit of
width at least $L/(2n)$ somewhere. It locates the precise difficulty
for a superlinear certificate that uses such splits.

\section{One circuit saturating an entire partition}\label{sec:partition}

For $S\subseteq[n]$ and $e\in\F^{[n]\setminus S}$, the residual
$f_{S,e}$ is the word $(f(t,e):t\in\F^S)$ in a fixed coordinate
order. Let $R_S(f)$ count distinct such words as $e$ varies. A
partition into nonempty blocks $B_i$ gives $b_i=|B_i|$ and
$R_i=R_{B_i}$. Counting words and assignments separately gives
\[
 R_i(f)\le M_i=2^{\min(2^{b_i},\,n-b_i)} .
\]
Throughout the rest of the paper put
\begin{equation}\label{eq:h}
 h=\min\{j\ge0:2^j+j\ge n\}.
\end{equation}
In this section only, $q=\min(h,\max_i b_i)$ is an address length,
unrelated to selector prices.

\begin{theorem}[Simultaneous saturation]\label{thm:saturation}
At every $n\ge1$, for each partition there is one Boolean function
$F$ with an $O(n)$-gate, $O(\log n)$-depth DAG such that, for every $i$,
\[
 M_i\le259R_i(F),\qquad
 R_i(F)=M_i\quad\text{if }b_i\notin\{q-2,q-1,q\}.
\]
All constants are absolute.
\end{theorem}

\subsection{The common address and data}

For $n=1$ take the input itself. Suppose $n\ge2$, so $h\ge1$.
Minimality gives $n\ge 2^{h-1}+h$, whence
\begin{equation}\label{eq:capacity}
 D=n-q\ge2^{q-1},\qquad 2^q\le 2n .
\end{equation}
The first $\min(b_i,q)$ inputs of each block contribute to address
columns $1,\ldots,\min(b_i,q)$, numbered from low to high. Order
each column by block order. Each is nonempty. For a column of $p$
bits $y_1,\ldots,y_p$ form
$P_j=y_1+\cdots+y_j$ over $\F$. Use $P_p$ as its address bit and
retain $P_1,\ldots,P_{p-1}$ as data. The untouched inputs are also
data. The address $A$ and the $D$ data coordinates $U$ determine
every input, since $y_j=P_j+P_{j-1}$ with $P_0=0$.
Thus $(A,U)$ are independent coordinates of an invertible linear map.

Permute the entire data list as specified below, then truncate to
$2^q$ slots or pad with zeros. Write the resulting table as $Z$,
indexed by $\F^q$ in binary order. The function is
\[
                         F(x)=Z(x)_{A(x)} .
\]
A balanced scan computes all prefixes of a column. Pad with zeros
to a power of two, compute subtree totals upward, then send preceding
totals downward. The left child inherits its parent's preceding total,
and the right child adds the left subtree total to it. This gives the
sum before each leaf, to which its bit can be added. Each node uses
constantly many gates in constant depth per traversal. The padded
column lengths sum to at most $2n$. A binary selection tree halves
the table at each level using two ANDs and an OR per selection and
shared address negations. By \eqref{eq:capacity} the combined size
is $O(n)$ and the depth is $O(\log n)$.

On the slice $A=0$, an addressed input is a sum of two adjacent
retained prefixes, a first or last retained prefix alone, or zero
in a singleton column. The nonzero representations within any one
block have disjoint supports because they lie in distinct columns.

\begin{lemma}[Reduced marking]\label{lem:mark}
For $q\ge4$ one permutation of all $D$ data coordinates puts
$2^{q-3}$ unmarked entries first, while every nonzero representation
in columns $1,\ldots,q-3$ contains a marked entry.
\end{lemma}
\begin{proof}
In just those columns mark the odd-numbered retained prefixes and
the last retained prefix, if present. This hits each adjacent pair
and both endpoint singletons. A column with $j$ retained prefixes
uses at most $j/2+1$ marks. There are therefore at least
\[
 D/2-(q-3)\ge2^{q-2}-(q-3)\ge 2^{q-3}
\]
unmarked entries, since $2^{q-3}\ge q-3$. Put that many unmarked
entries first and order the rest arbitrarily, before truncation.
\end{proof}

For $q\le3$ use any order, since no positive size is at most $q-3$.
For example, block sizes $(1,3,4,4)$ give $q=4$ and $D=8$.
The columns retain $3,2,2,1$ prefixes, respectively. Marking in all
four columns would mark seven of the eight entries, leaving only one
unmarked slot. Marking just the first column leaves six choices for
the two slots needed by the singleton block.

\subsection{Normalized words and occupied positions}

Fix a block of size $b\le q$. Embed $H=\F^b$ in the low address bits,
so its positions come first. Let
\[
 d=\min(2^b,D)=\min(2^b,n-b).
\]
For $b=q$ the identity is immediate, and for $b<q$ it follows from
$2^b\le2^{q-1}\le D\le n-b$. Sample $U$ uniformly on the slice $A=0$,
then keep the sampled inputs outside the block fixed. This samples
only some outside assignments when higher address bits are constrained.
A lower bound on the number of words seen in this sample suffices.
Denote the
sampled block by $s\in H$, and by $z$ the restriction of $Z$ to $H$.
Its first $d$ positions, called occupied, are independent uniform
bits and its other positions are zero.

For a word $v$ on $H$ put $(T_s v)(t)=v(t+s)$. Toggling the block by
$u\in H$ changes the address by $u$ and the data table by a linear
function of $u$. Let $e(u)$ be the change at slot $u$ itself,
including zero for padding. This word $e$ is fixed independently of
the sample. Replacing $s$ by $t$ toggles the block by $t+s$, so the
residual is exactly
\begin{equation}\label{eq:norm}
                          W=T_s(z+e).
\end{equation}

Let $V\le H$ be the coordinate subspace of possible shifts, and
write $a=\dim V$, counting only nonzero input representations.
Of these, let $\rho$ have their whole support occupied, and let
$\pi:V\to\F^\rho$ select those shift coordinates. Their rows form
a matrix $P$ of disjoint nonempty supports of size at most two in
the occupied positions, extended by zero elsewhere. Thus $\pi s=Pz$.
Each remaining nonzero representation has a private unoccupied bit.
Conditionally on $z$, these $a-\rho$ coordinates are independent and
uniform, by varying the private bits. Hence every feasible pair
$(z,s)$ has probability $2^{-d-a+\rho}$.

For $b\le q-3$, Lemma~\ref{lem:mark} gives $\rho=0$ and $d=2^b$.
The word $z$ is then uniform on all positions independently of $s$.
Translation and addition of $e$ preserve uniformity, proving exact
saturation for these blocks.

\begin{lemma}[Collisions of normalized words]\label{lem:collision}
Under the preceding law, independent copies $W,W'$ satisfy
$\Pr[W=W']\le259\cdot 2^{-d}$.
\end{lemma}
\begin{proof}
Fix a difference $\delta=s'+s\in V$. Equality forces
\[
 s'=s+\delta,\qquad z'=T_\delta(z+e)+e .
\]
The forced second pair has probability zero or $2^{-d-a+\rho}$.
Its feasibility requires
\begin{equation}\label{eq:occ}
 P(I+T_\delta)(z+e)=\pi\delta .
\end{equation}
Write $k_\delta$ for the dimension of the subspace of the row space
of $P$ fixed by $T_\delta$. The matrix of the unknown occupied bits
in \eqref{eq:occ} has rank $\rho-k_\delta$. Indeed, a linear combination
of the rows of $P$ gives a vector $v$ supported on occupied positions.
The corresponding combination on the left vanishes on those positions
precisely when $v$ and $T_\delta v$ agree there, since the translation
is an involution. This agreement already accounts for the full weight
of $T_\delta v$, so they agree everywhere. The rows of $P$ are
independent, proving the rank formula.

Uniform occupied bits satisfy \eqref{eq:occ} with probability at most
$2^{-\rho+k_\delta}$. Multiplying by the second-sample probability
and summing over differences gives
\begin{equation}\label{eq:collsum}
 \Pr[W=W']\le 2^{-d-a}\sum_{\delta\in V}2^{k_\delta}.
\end{equation}
For $\delta\ne0$ let $a_\delta$ count rows individually fixed by
the translation. A singleton has no nonzero stabilizing translation,
and a pair has just one, the difference of its positions. Thus
$\sum_{\delta\ne0}a_\delta\le\rho$.

To count fixed combinations, assign one coefficient to each disjoint
row support and zero outside their union. Equating coefficients at
translated positions forms equivalence classes, some forced to zero.
Each free class contributes one dimension. A free singleton class
must be a row translated to itself, since none of its positions can
translate outside its support. All other free classes use at least two
rows. Consequently $2k_\delta\le\rho+a_\delta$, and at most one
\emph{nonzero} difference has $k_\delta>3\rho/4$. Also any nonzero
fixed combination has a support point translated to another support
point. There are at most $(2\rho)^2$ differences of points in the
combined support.

Allow a baseline of one per shift, then bound separately the zero
shift, the possible exceptional nonzero shift, and all other shifts
with positive dimension. Since $a\ge\rho$,
\[
 2^{-a}\sum_{\delta\in V}2^{k_\delta}
 \le 1+2\cdot2^{\rho-a}+4\rho^2 2^{3\rho/4-a}
 \le 3+4\rho^2 2^{-\rho/4}\le259 .
\]
For the last inequality, $x^2 2^{-x/4}$ on $x\ge0$ is maximized at
$8/\ln 2$ with value $64/(e\ln 2)^2<64$, where $e$ here denotes
Euler's number. The bound includes $\rho=0$. Apply \eqref{eq:collsum}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:saturation}]
For $b\le q$, if the word probabilities are $p_w$, Cauchy--Schwarz
gives $1\le R_i(F)\sum_w p_w^2$. The sum is the collision probability.
Lemma~\ref{lem:collision} yields $259R_i(F)\ge2^d=M_i$, with exact
saturation already shown for $b\le q-3$.

For $b>q$ we have $q=h$, so $D\le2^q$ and the full data list fits.
Write $t$ for the addressed block bits and $y$ for its remaining
bits. The address is $t+s$ for a fixed outside shift $s$. Choose one
free data bit of $y$ in a known slot $j$. Toggling it changes no other
table entry or address. Its derivative in the residual, the XOR of
the two values, is one exactly at $t=j+s$. This recovers $s$.
Set $y=0$. For each slot $u$ evaluate at $t=u+s$ and undo the
known change at slot $u$ caused by toggling the addressed block
by $u$ from its normalized value $s$. This recovers the entire table
at $A=0,y=0$. Undo the permutation and the column differences to
recover all outside inputs. The $2^{n-b}$ assignments are therefore
distinct as residuals, which is the maximum since $b>h$.
\end{proof}

For example, let a nonnegative score $g$ of the count vector be
coordinatewise monotone and satisfy $g(x)\le K g(y)$ whenever
$x/259\le y\le x$ on its domain. If this score is bounded by $C(f)$
for every $f$, then $g(R(f))\le g(M)\le K g(R(F))=O(Kn)$, where
$M=(M_i)_i$. Monotonicity and stability alone give no size bound.

\section{Weighted tests on overlapping sets}\label{sec:tests}

Counts forget which words occur. To retain their identities, we use
two types of tests, separated at the threshold \eqref{eq:h}. The rule
depends only on the size of the active set $S$.

\begin{definition}[Residual tests]\label{def:tests}
For $b=|S|$, put $N=2^b$ and $D'=n-b$.
\begin{itemize}
\item If $N<D'$ (equivalently $b<h$), a test specifies a word $w$
of length $N$ and asks whether $f_{S,e}=w$ for some outside assignment
$e$.
\item If $N\ge D'$ (equivalently $b\ge h$), partition the outside
assignments by equality of $f_{S,e}$. Choose one representative per
class. A test specifies an assignment $e$ and asks whether it is
chosen.
\end{itemize}
For a given $S$ the same choices serve all tests. Choices for
different sets are independent decisions. In particular, equality
$N=D'$ belongs to the assignment case.
\end{definition}

To see why the distinction at equality matters, take $n=2^b+b$.
There are $m=2^{2^b}$ possible words and $m$ outside assignments.
Give the first half of the assignments a common word and the other
half a uniform sample of $m/2$ distinct words. This defines a random
function by its residual table. Each word occurs with probability
at least $1/2$. Yet if the first half of the assignments have unit
weight and all others have zero weight, only one unit can be captured.

A word test allows a compatible system of prescribed slices on one
active set, all with the same outside witness. Complete unspecified
entries arbitrarily. Success for that word implies all the prescribed
slices. Different word tests in a conjunction may use different
outside witnesses. We impose no relation between them.

Fix $r\ge1$. A request $J$ is a conjunction of at most $r$ tests on
arbitrary, possibly overlapping sets. Repetitions are harmless. Give
the requests nonnegative real weights $\omega_J$ before choosing the
function. There are finitely many requests after identifying duplicates.
Write
\begin{equation}\label{eq:score}
 W_{\rm tot}=\sum_J\omega_J,\qquad
 \Phi_\omega(f)=\max_{\mathcal R}\sum_J
   \omega_J\,\mathbf 1\{J\text{ holds for }(f,\mathcal R)\},
\end{equation}
where $\mathcal R$ is a simultaneous representative system. In
particular, the maximum is outside the sum.

\subsection{Three measures for the exposed affine outputs}

We will construct a scalar function by selecting from affine tables.
Expose all entries of all branch tables as additional, unselected
outputs, with combined map $x\mapsto\widetilde Cx+\widetilde c$ on the
original inputs. Columns unused by a table are zero. Denote the actual
DAG by $G$. For each positive integer $d$ define the following minima.

\begin{enumerate}
\item $T_d$ is the least $t$ such that one common map
$\sigma:\F^n\to\F^t$ suffices for every table output $j$. Its decoder
may read $\sigma(x)$ and $x|_{I_j}$ for a fixed set $I_j\subseteq[n]$
of size at most $d$. Both the map and the decoders may be nonlinear
and have unrestricted computation cost.
\item The minimum rank under rowwise edits is
\[
  Q_d=\min_{\max_j\wt(E_j)\le d}\rk_{\F}(\widetilde C+E),
\]
where $E_j$ is row $j$ and $\wt$ is Hamming weight. We use this
rowwise form of rigidity throughout.
\item $P_d(G)$ is the minimum number of wire deletions after which
every exposed table output has at most $d$ distinct original input
ancestors. A wire is a directed connection to an input port. A
single connection before broadcast can be cut once, implemented
below by a buffer with one incoming connection. Ancestors are counted
by graph paths, even when contributions could cancel algebraically.
\end{enumerate}

\begin{theorem}[Joint capture and exposed tables]\label{thm:joint}
For each fixed $r\ge1$ there are constants $\kappa_r,\eta_r>0$
and $n_r$ such that for every $n\ge n_r$ and every weighting in
\eqref{eq:score}, some DAG $G$ of size $O_r(n)$ and depth
$O_r(\log n)$ computes a scalar $F$ with
\begin{equation}\label{eq:capture}
                   \Phi_\omega(F)\ge\kappa_r W_{\rm tot}.
\end{equation}
The same DAG exposes the affine tables above. Simultaneously for all
integers $8\le d\le\eta_r n$,
\begin{equation}\label{eq:tradeoff}
 T_d=\Theta_r(n/d),\qquad Q_d=\Theta_r(n/d),\qquad
 P_d(G)=\Theta_r(n/d).
\end{equation}
The constants are uniform in $n,d$ and the weighting.
\end{theorem}

Sections~\ref{sec:random} and~\ref{sec:table} prove the theorem.
Equation~\eqref{eq:tradeoff} asserts matching orders of growth.
It makes no assertion of numerical equality between the three minima.
The graph condition concerns the exposed affine rows. A scalar final
gate can be isolated by deleting its at most two incoming wires,
and one unrestricted summary can equal the scalar answer. Our result
gives no tight bound for general Valiant depth reduction.

\begin{corollary}[Continuation charges]\label{cor:weights}
On a partition, give each possible small-block word an arbitrary
nonnegative weight and each large-block outside assignment an
arbitrary nonnegative weight. Sum the weights of occurring words and
the largest assignment weight in each large-block residual class.
Some linear-size, logarithmic-depth circuit captures a constant fraction
of all available weight. If the score is universally bounded by
$C(f)$ at that length, even the total available weight is $O(n)$.
More generally, universal size soundness of \eqref{eq:score} implies
$W_{\rm tot}=O_r(n)$.
\end{corollary}
\begin{proof}
For $r=1$ the choices maximizing \eqref{eq:score} can be made
separately in each class, giving precisely the stated sum. Apply
Theorem~\ref{thm:joint}. For all fixed $r$, under the additional
soundness hypothesis, $\kappa_r W_{\rm tot}\le\Phi_\omega(F)
\le C(F)\le O_r(n)$, since we may ignore the extra outputs.
For partitions Appendix~\ref{sec:ensemble} gives the fraction $1/7$
at every length.
\end{proof}

Capture makes sense without any soundness assumption. For example,
exact size soundness at $r=1$ forces each standalone assignment weight
to vanish. A free projection has size zero and any named assignment
can represent its own class for that projection. The distinction also
matters for joint count scores, for which the constant-in-$f$ score
$n^2$ survives any coordinatewise shrinkage.

\section{A distribution of shared affine tables}\label{sec:random}

Fix $r$ before the length and set
\[
 \ell=\ceil{\log r},\qquad N=n-\ell,\qquad
 p=h+\ceil{\log(4r)},\qquad M=2^p .
\]
Here $N$ counts inputs in one branch. Choose $\ell$ distinct original
input positions uniformly as selectors of $2^\ell$ branches. In a
branch write $x\in\F^N$ for the remaining inputs. Independently for
each branch use the affine multiplexer
\begin{equation}\label{eq:mux}
                A=a+Hx,\qquad F_{\rm br}(x)=(Cx+c)_A .
\end{equation}
The offset $a\in\F^p$, address matrix $H\in\F^{p\times N}$ and
mask $c\in\F^M$ are mutually independent and uniform, and independent
of the scan matrix $C\in\F^{M\times N}$ described below. Table indices
are $p$-bit addresses. Since $2^{h-1}+h\le n\le2^h+h$ for $n\ge2$,
we have $h=O(\log n)$, $M=\Theta_r(n)$ and $M\ge n$ for all
sufficiently large $n$.

\subsection{Prefix scans and a conditioning event}

Place eight independent uniform marks on $[0,1]$ for each row and
$L$ independent uniform marks for each input, all independent. Here
$L=L(r)$ will be an even integer at least two. Read the XOR of all
preceding input occurrences at each row mark, counting repeated
occurrences. The sum of the eight readings is that row of $Cx$.
Almost surely all marks are distinct. The wiring needs only their
order.

For a fixed sum of $s$ distinct rows, hold the row marks fixed.
One input occurrence contributes when it precedes an odd number of
the $8s$ marks. Denote the total length of these intervals by $z$ and
write $u=|1-2z|$ for the absolute bias. The letter $u$ in this section
always denotes this bias.

\begin{lemma}[Spacings and acceptance]\label{lem:spacing}
Before conditioning, the density of $u$ on $[0,1]$ is a constant
multiple of $(1-u^2)^{4s-1}$, with constant $O(\sqrt s)$.
For a sufficiently small absolute $\alpha>0$, with probability at
least $1/2$ the row marks satisfy
\begin{equation}\label{eq:accept}
 1-u\ge\alpha\sqrt{s/m}
 \quad\text{for every nonempty sum of $s$ of the first $m$ rows,
 for every dyadic $m\le M$.}
\end{equation}
We call $2^j$ dyadic for each integer $j\ge0$.
\end{lemma}
\begin{proof}
The joint density on the ordered region of the $8s$ marks is
$(8s)!$, since all orders are equally likely. Passing to gaps is
a triangular change of variables with unit Jacobian, leaving a
uniform point on the simplex of $8s+1$ gaps with total one.
Exactly $4s$ alternating gaps contribute. The volumes of the two
groups of gaps with totals $z$ and $1-z$ scale as $z^{4s-1}$ and
$(1-z)^{4s}$, respectively, since a group of $k$ gaps has $k-1$
free coordinates, each scaling with the total. Thus $z$
has the $\mathrm{Beta}(4s,4s+1)$ density. Adding the contributions
of $z=(1-u)/2$ and $z=(1+u)/2$, each with Jacobian $1/2$, gives the
claimed power. Its integral from zero to $1/\sqrt{8s}$ is at least
$1/(2\sqrt{8s})$ since
$(1-1/(8s))^{4s-1}\ge1-(4s-1)/(8s)$. This bounds the normalizer.

On the interval $1-u<\varepsilon$ the density is at most
$O(\sqrt s)(2\varepsilon)^{4s-1}$. Integrating over width
$\varepsilon=\alpha\sqrt{s/m}$ and taking a union bound at fixed $m$
gives
\begin{align*}
 \Pr[\text{failure at }m]
 &\le\sum_{s=1}^m O(\sqrt s)(em/s)^s
                 (2\alpha\sqrt{s/m})^{4s}\\
 &\le \frac{O(1)}m\sum_{s=1}^m s^{3/2}(16e\alpha^4)^s
   =O(\alpha^4/m).
\end{align*}
Here $\binom ms\le(em/s)^s$ follows by bounding the $s$th term of
$(1+s/m)^m\le e^s$, and $(s/m)^s\le s/m$. For $16e\alpha^4\le1/2$
the series after its first power has an absolute bound.
Sum over dyadic $m$, using $\sum_{j\ge0}2^{-j}=2$, and decrease
$\alpha$ to make the total failure probability at most $1/2$.
\end{proof}

In each branch sample the row marks conditioned on \eqref{eq:accept}.
The input occurrences retain their independent uniform law.

\begin{lemma}[Kernel estimate for a fixed submatrix]\label{lem:kernel}
For a suitable fixed even $L(r)$, let $b\in\{h-1,h\}$,
$K=2^b$ and $D=N-b$. For every \emph{fixed} choice of $K$ rows
and $D$ columns of the conditioned scan, the submatrix $B$ satisfies
\[
                       \E|\ker B|=O_r(1+2^{D-K}).
\]
\end{lemma}
\begin{proof}
For fixed row marks, one occurrence has mean parity sign $1-2z$.
The $L$ independent occurrences of one input multiply the signs,
giving mean $u^L$ since $L$ is even. Different columns are independent.
Thus a fixed left vector of weight $s>0$ annihilates all $D$ columns
with conditional probability $((1+u^L)/2)^D$.

For large enough $n$, $c_r M\le D\le M$ with $c_r>0$. Condition
\eqref{eq:accept} at $m=M$ gives $1-u^L\ge\alpha\sqrt{s/M}$.
The expected contribution to the left kernel from
$1\le s\le\delta M$ is at most
\[
 \sum_{1\le s\le\delta M}
 \exp\left(s\ln(eM/s)-\tfrac12 D\alpha\sqrt{s/M}\right).
\]
Choose $\delta>0$ so small that $\sqrt t\ln(e/t)\le c_r\alpha/4$
for $0<t\le\delta$, using its limit zero at the origin. Each summand
is at most $\exp(-c_r\alpha\sqrt{sM}/4)$, whose sum is bounded
uniformly in $M$ since $\sqrt{sM}\ge s$.

Now choose $L$ even with $(1-\alpha\sqrt\delta)^{L-2}\le\delta$.
For $s>\delta M$, on acceptance,
$Du^L\le D\delta u^2\le su^2$. We can remove the acceptance
indicator after this bound and pay at most two for conditioning, by
Lemma~\ref{lem:spacing}. For each such vector the probability is
therefore at most
\[
 O(2^{-D}\sqrt s)\int_0^1 \exp(su^2)(1-u^2)^{4s-1}\,du
 \le O(2^{-D}\sqrt s)\int_0^\infty e^{-(3s-1)u^2}\,du
 =O(2^{-D}).
\]
The last integral scales as $(3s-1)^{-1/2}$ by substitution.
There are at most $2^K$ vectors. Adding the zero vector gives
$\E|\ker B^{\mathsf T}|=O_r(1+2^{K-D})$. Rank-nullity gives
$|\ker B|=2^{D-K}|\ker B^{\mathsf T}|$ for each realization,
as desired.
\end{proof}

The estimate is in expectation for each specified submatrix. It does
not require one matrix to satisfy a worst-case rank bound on all
choices of rows and columns.

\subsection{Conditioning on one word}

Fix $S$ of size $b\in\{h-1,h\}$ among the $N$ inputs of a branch.
Continue to use $K=2^b$ and $D=N-b$. Write $\bar S$ for the other
inputs of that branch. We identify vectors on disjoint supports with
their zero extensions. For $e\in\F^{\bar S}$ let
$W_e(t)=F_{\rm br}(e+t)$ for $t\in\F^S$. A union bound over the
$K-1$ nonzero vectors gives
\begin{equation}\label{eq:inject}
                   \Pr[H_S\text{ not injective}]\le (K-1)/M.
\end{equation}

\begin{lemma}[Competing witnesses]\label{lem:competitors}
Fix an injective value of $H_S$. For every $e$, the word $W_e$ is
uniform. Even conditional on $a+He=y$ and $W_e=w$, for any prescribed
$w'$ we have
\[
             \E\card{\{e':W_{e'}=w'\}}=O_r(1+2^{D-K}).
\]
\end{lemma}
\begin{proof}
Given $y$, the row set $R=y+\im H_S$ contains $K$ distinct addresses.
For every $C,H_{\bar S}$ the conditioning prescribes one value of $a$
and one value for each of $K$ independent mask bits. Its likelihood
is $2^{-K}/M$ for every pair of matrices. This proves uniformity and
preserves their joint law, including independence. Masks outside $R$
remain fresh.

The zero difference $z=e'+e=0$ contributes at most one. For each
fixed nonzero $z$, $Hz$ is uniform. The address cosets $R$ and $R+Hz$
are disjoint or identical. All disjoint cases together contribute at
most $2^D 2^{-K}$ by the fresh masks. In an identical case write
$Hz=H_Sv$ with unique $v\in\F^S$. The mask at the address of $e'+t$
is the same as at $e+(t+v)$. Thus a necessary condition is
\begin{equation}\label{eq:overlap}
 C_{y+H_S(t+v)}(z+v)=w'(t)+w(t+v)
                         \qquad(t\in\F^S),
\end{equation}
where a subscript denotes the indicated row.

Fix $v$ and $C$ and sum over \emph{nonzero} $z$ first. For each
candidate the shift condition has probability $1/M$ over $H_{\bar S}$.
Equation~\eqref{eq:overlap} is an affine system in $z$ with coefficient
matrix $C_{R,\bar S}$ up to row order. It has at most
$|\ker C_{R,\bar S}|$ solutions. Hence all identical cases contribute
at most $(K/M)\E|\ker C_{R,\bar S}|$. The row set was fixed by the
conditioning, so Lemma~\ref{lem:kernel} applies. Adding the other two
contributions proves the claim.
\end{proof}

\begin{lemma}[The two threshold sizes]\label{lem:threshold}
Conditional on any injective $H_S$ in the target branch, the following
bounds hold.
\begin{enumerate}
\item At $b=h-1$ a prescribed word occurs with probability
$\Omega_r(1)$ in that branch.
\item At $b=h$ a prescribed outside assignment, including its branch
label, has expected residual class size $O_r(1)$ across all branches,
provided $S$ avoids the selectors.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $Z$ count witnesses for the desired word in the first case.
Uniformity gives $\E Z=\mu=2^{D-K}$. Since
$n\ge 2^{h-1}+h$, we have $\mu\ge2^{-\ell}$. Expand one copy
of $Z$ in $Z^2$ and condition on each successful witness, averaging
over its address offset. Lemma~\ref{lem:competitors} gives
\[
 \E Z^2=\sum_e\Pr[W_e=w]\,\E[Z\mid W_e=w]
       =O_r(\mu(1+\mu)).
\]
Cauchy--Schwarz applied to $Z\mathbf 1_{\{Z>0\}}$ gives
$\Pr[Z>0]\ge(\E Z)^2/\E Z^2=\Omega_r(1)$.

At $b=h$ we have $D\le K$. Take $w'=w$ in
Lemma~\ref{lem:competitors} and average over the target word and
offset. This bounds the expected number of assignments in that branch
giving the same word by $O_r(1)$. In a different branch the word for
each fixed assignment is independent of the uniform target, even
if its own address restriction fails to be injective. Such assignments
add at most $(2^\ell-1)2^{D-K}$ in expectation.
\end{proof}

\subsection{One conjunction at a time}

\begin{lemma}[Simultaneous tests]\label{lem:joint}
Sample the circuit as above. Given the resulting function, choose
representatives uniformly and independently for each class of each set.
For each fixed conjunction of at most $r$ tests the probability of
success is bounded below by a positive constant depending only on $r$,
uniformly for all sufficiently large $n$.
\end{lemma}
\begin{proof}
Enlarge each small set to size $h-1$ and extend its word by ignoring
the added arguments. Any witness restricts to a witness for the
original test, by fixing the extra arguments to zero. For each distinct
large set choose \emph{one} $h$-subset and use it for all tests on that
set. Extend each named outside assignment by zeros on the discarded
coordinates. This map is injective on assignments. Equality of two
original words implies equality after restriction, so each original
class injects into its restricted class.

The probability that some selector lies in one of the chosen active
sets is at most $\ell rh/n=o(1)$. Fix a selector placement avoiding
them. Each extended large assignment now prescribes a branch. Assign
each small request a distinct branch avoiding all those labels. There
are enough labels because $2^\ell\ge r$. Small tests can have different
witnesses even when their sets overlap. By \eqref{eq:inject} and
Lemma~\ref{lem:threshold}, all allocated small branches succeed with
probability at least a constant $\xi_r>0$, by independence. All named
large assignments have injective restrictions in their prescribed
branches with probability at least $1-r2^h/M\ge3/4$. This event
involves only the other branches and is independent of the small
successes.

We must still prevent two different names on the same original set
from competing for one representative. Consider such a pair after
restriction, with $K=2^h$. In different branches the probability of
collision together with injectivity is at most $2^{-K}$ by uniform
masks. In one branch the nonzero outside difference has zero address
shift with probability $1/M$. For a nonzero overlapping shift the
addresses are paired by a fixed-point-free involution. Conditioning
on the matrices and offset, equality requires a prescribed XOR of
the two masks in each of $K/2$ disjoint pairs. This costs at most
$2^{-K/2}$. Disjoint cosets cost $2^{-K}$. Thus the joint event of
collision and the relevant injectivity has probability at most
$1/M+2^{-K/2}+2^{-K}=o(1)$ per pair.

For each large target the probability that its restriction is injective
and its original class has more than $B_0$ members is $O_r(1/B_0)$,
by the class injection, Lemma~\ref{lem:threshold} and Markov's
inequality. These estimates condition at most on the individual
restriction needed for the estimate. Subtract the joint bad-event
bounds from $3\xi_r/4$, without conditioning the class estimates on
all successes. There are at most $r$ targets and $\binom r2$ pairs.
Choose a constant $B_0=B_0(r)$ large enough and then $n$ large enough
to leave positive probability bounded away from zero. Distinct names
on each original set are now in distinct classes, each of size at most
$B_0$. Uniform independent choices in the \emph{original} classes
retain all names with conditional probability at least $B_0^{-r}$.
Accounting for the selector event proves the lemma.
\end{proof}

\section{The same scan at every locality scale}\label{sec:table}

\subsection{Density and nonlinear summaries}

\begin{lemma}[Density of the first branch]\label{lem:density}
There are constants $\beta,\gamma>0$ such that with probability
$1-o(1)$ the first branch has the following property. For every
dyadic $m\le\gamma n$, the sum of any at least $m/2$ of its first
$m$ rows has weight at least $\beta n$.
\end{lemma}
\begin{proof}
Condition on accepted row marks. For each such sum
$1-u\ge\alpha/\sqrt2$ by \eqref{eq:accept}. Each independent
column contributes one with probability
$(1-u^L)/2\ge\rho=\alpha/(2\sqrt2)$. For the weight $Y$,
$\E 2^{-Y}\le(1-\rho/2)^N$. Hence the probability some sum fails
is at most
\[
        n\,2^{(\beta+\gamma)n}(1-\rho/2)^N,
\]
by Markov's inequality and a union bound over at most $n2^{\gamma n}$
choices. Taking $\beta=\gamma=\rho/16$ makes this $o(1)$ since
$N\ge n/2$ and $\ln(1-\rho/2)\le-\rho/2$. The bound is uniform
over accepted marks.
\end{proof}

\begin{lemma}[Local inputs and rank]\label{lem:summary}
Assume the density property of Lemma~\ref{lem:density}. For some
$\eta_r>0$ and all $8\le d\le\eta_r n$, one has
$T_d=\Omega_r(n/d)$. For any implementation and any $d$,
\[
                         T_d\le Q_d,\qquad T_d\le P_d(G).
\]
\end{lemma}
\begin{proof}
Take the largest dyadic $m\le\min(\gamma n,\beta n/(2d))$.
For example, take $\eta_r\le\beta/4$ and $n$ sufficiently large
that the minimum is at least one. Rounding down loses a factor of
at most two, and $m=\Theta_r(n/d)$.

Fix the union of the local sets used by the first $m$ output decoders
of the first branch. This fixes at most $md\le\beta n/2$ input
coordinates. Delete their columns from the first $m$ rows. Every sum
of at least $m/2$ rows remains nonzero, since previously it had
weight at least $\beta n$. If the remaining rank were less than
$m/2$, the left kernel would have dimension greater than $m/2$.
In echelon form set all its free coordinates to one and solve for
the pivots. The resulting relation uses more than $m/2$ rows, a
contradiction. Thus even with all these local inputs fixed at zero,
the affine outputs take at least $2^{m/2}$ patterns. The common
summary must distinguish them, so $t\ge m/2$ for every admissible
summary. This argument imposes no linearity on the decoders.

For any eligible edit $E$, give all decoders the values of a basis
of the row space of $\widetilde C+E$ on the input. Row $j$ is
recovered from those parities, its at most $d$ corrections and the
hardwired mask. This gives $T_d\le Q_d$. Conversely, expressing
each linear row as a combination of $t$ common parities plus a
linear form on at most $d$ inputs yields such an edit of rank at
most $t$, by taking the local forms as the rows of $E$. This exact
equivalence concerns linear decompositions.

Finally, for any eligible deletion supply the value of each deleted
wire in the uncut graph as one summary bit. Evaluate backward from
each output, stopping at those wires and using only its remaining
original input ancestors. Topological evaluation restores the
original value, proving $T_d\le P_d(G)$.
\end{proof}

\subsection{A fixed circuit and its cut positions}

\begin{lemma}[Implementation and upper bounds]\label{lem:implementation}
Every realization of \eqref{eq:mux} has a common implementation with
all exposed tables and the scalar output in $O_r(n)$ gates and
$O_r(\log n)$ depth. For every $8\le d\le\eta_r n$ in that same DAG,
$P_d(G)=O_r(n/d)$ and $Q_d=O_r(n/d)$.
\end{lemma}
\begin{proof}
In each branch sort the $LN+8M$ marks in their sampled order and pad
the list to a power of two with zeros. Input occurrences carry their
input bits and row marks carry zero. The balanced up-and-down scan
of Section~\ref{sec:partition} supplies the preceding parity at every
row mark in linear size and logarithmic depth. XOR each row's eight
readings and add its mask bit to expose the row. The mask can be
folded into the first reading by a possible negation.

To compute $Hx$, group inputs by their $p$-bit column labels.
Take a balanced parity of each group separately, with empty groups
giving zero. On the complete binary trie of the $M$ labels, a node
of height $j$ returns its total parity and the $j$ sums contributed
by the varying suffix bits. At a leaf only the total is needed.
At an internal node the total is the XOR of the child totals, the
leading sum is the right total, and each other sum is the XOR of
the corresponding two child sums. This recurrence computes precisely
the label-weighted parities at the root. Each level adds constant
depth, and the trie costs
$\sum_{j=0}^p O(M(j+1)/2^j)=O(M)$ gates. Add $a$ and decode all
addresses by extending prefix indicators with both next literals.
The geometric sum of the numbers of indicators is $O(M)$.

For the scalar output, gate each reading, with the mask already
included once per row, by that row's address indicator. Use a second
balanced XOR tree in mark order with these values at the row marks
and zeros at all other leaves. Exactly the selected row contributes.
A final multiplexer on the $\ell$ selectors chooses a branch.
The $2^\ell$ branches and $L$ are fixed with $r$. All counts and
depths therefore have the asserted orders.

Provide a single incoming wire before the prefix of \emph{each}
subtree is distributed, using double negation as a buffer. Do the
same at subtree exits of the second tree. This adds constant cost
per node and constant depth per level, even with all possible
frontiers present. For a given $d$ take subtrees of width
\[
         w=2^{\floor{\log(d/8)}},\qquad d/16<w\le d/8 .
\]
The padded tree is large enough for this level. Cut the incoming
prefix of each such subtree. Each reading now reaches only original
inputs occurring within its subtree, at most $w$ of them. This holds
because a downward prefix inside depends only on the boundary prefix
and upward totals from that subtree. Each exposed row uses eight
readings and thus has at most $8w\le d$ original input ancestors.
The total padded length is $O_r(n)$, so this uses $O_r(n/d)$ wires.

If the scalar output is also retained under the same condition,
cut the corresponding subtree exits of the second tree and the
branch selectors before broadcast. This stops paths through the
address decoder to the final output. Constants are free here. If
synthesized as $x\land\neg x$ and its negation, buffer and cut the
constant supply before broadcast as well. These extra cuts have
the same asymptotic budget.

For the rank upper bound, every unmasked row is the sum of its
within-subtree linear contributions and a combination of the cut
prefix parities. Take the local contributions as the edit, of weight
at most $8w$ in each row. The remaining rows lie in the span of
$O_r(n/d)$ prefix forms. This holds for the stacked matrix of all
branches, with selector columns set to zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:joint}]
Let $\mathcal D$ denote the density event of Lemma~\ref{lem:density}.
By Lemma~\ref{lem:joint}, every individual conjunction succeeds with
probability at least some $\tau_r>0$. For each one separately,
\[
 \Pr[\mathcal D\ \text{and }J\text{ succeeds}]
    \ge \tau_r-\Pr[\mathcal D^{\,c}]\ge\tau_r/2
\]
for all sufficiently large $n$, uniformly in the request. We need
no union bound over the support of the weighting. Multiply by
$\omega_J$ and sum. The expected captured weight times
$\mathbf 1_{\mathcal D}$ is at least $\tau_r W_{\rm tot}/2$. Thus
some realization in $\mathcal D$ and one simultaneous choice of
representatives achieve \eqref{eq:capture} with $\kappa_r=\tau_r/2$.
When all weights vanish take any realization in $\mathcal D$.
Only finitely many mark orders, matrices, masks, offsets, selector
choices and representative systems affect the result.
Lemmas~\ref{lem:summary} and~\ref{lem:implementation} now give all
three bounds in \eqref{eq:tradeoff} for this one graph. Only the cut
positions, edits and decoders vary with $d$.
\end{proof}

All probabilistic assertions above hold for every sufficiently large
$n$ once $r$ is fixed. The weights can vary with $n$ and precede the
choice of the witness. No length transformation occurs. The class
permits conjunctions of bounded size, with common witnesses inside a
word test. It does not impose prescribed relations among the outside
witnesses of different word tests or charge for computing an arbitrary
summary.

\section{Machine Verification and Scope}\label{sec:lean}

The public package, including the manuscript and Lean sources, is
available at
\begin{center}
{\small\release}
\end{center}
The Lean 4.36.0 snapshot contains 26 modules including the root and
299 named theorems. It imports only \decl{Init} externally and has no
Mathlib dependency and zero \decl{sorry} placeholders. The recorded
axiom audit reports 14 axiom-free theorems. All other dependencies
reported by {\small\texttt{\#print axioms}} are among \decl{propext},
\decl{Classical.choice} and \decl{Quot.sound}. The release reports
successful fresh kernel replay with
{\small\texttt{lake env leanchecker --fresh SharedDAGBarriers}}. Replay checks
the stated declarations, including their hypotheses.

The declaration names below omit the common namespace
\decl{SharedDAGBarriers.} and follow \decl{Lean4/TheoremMap.md}.
This section specifies which statements are conditional in Lean.
The library uses natural units for prices, joint potentials and
weights, and integers for signed scores. Common denominators can be
cleared for finite rational data. The real-valued versions, including
real infima and arbitrary nonnegative real weights, are justified by
the proofs in this paper.

\begingroup
\raggedright
\setlength{\parindent}{1em}
\subsection{Selector and sorting results}

\paragraph{Lemma~\ref{lem:history} and Theorem~\ref{thm:largest}.}
\decl{Selector.containing_history} and \decl{Selector.envelope_rules}
use a minimum over containing histories. The price bounds use
\decl{Selector.optimal}, \decl{Selector.price_floor} and
\decl{Selector.price_ceiling}. The two directions of the lookup
characterization use \decl{Selector.truth_table},
\decl{Selector.telescope}, \decl{Selector.dominated},
\decl{Selector.residual_bound}, \decl{Selector.scores_of_step},
\decl{Selector.lookup_scores} and \decl{Selector.largest}. The
partition is represented by its same-cell relation, which suffices
for the determining-set argument.

\paragraph{Proposition~\ref{prop:square}, Theorem~\ref{thm:sharp}
and Corollary~\ref{cor:growth}.}
\decl{Selector.Graph.rank_step}, \decl{Selector.Graph.square_increment},
\decl{Selector.Graph.joint_potential} and
\decl{Selector.Graph.joint_not_submodular} check the scaled square
and its violation on wire sets. The counting proof uses
\decl{Selector.Counting.sliced}, \decl{Selector.Counting.compile},
\decl{Selector.Counting.unambiguous} and
\decl{Selector.Counting.bit_count}. It encodes a backward slice by
masks and padded tables.
\decl{Selector.Counting.certified_exists},
\decl{Selector.Counting.certified_sharp} and
\decl{Selector.Counting.sharp_ceiling} give the two-regime estimate
for $n\ge8$ in integer units,
\[
 \min(nq,2^{\floor{n/2}}u)\le25 S_u(n),\qquad S_u(n)\le2nq .
\]
The finer minimization over all arities and caps in \eqref{eq:sharp}
is proved in prose. \decl{Growth.infinitely_often},
\decl{Growth.eventually_each} and \decl{Selector.Counting.certified_growth}
check the two polynomial growth equivalences in gate units. The
asymptotic linear comparisons follow here from \eqref{eq:two}.

\paragraph{Lemma~\ref{lem:stable} and Theorem~\ref{thm:raz}.}
The signed mass and predecessor arguments are in
\decl{Sorting.mass_total}, \decl{Sorting.predecessor_inclusion},
\decl{Sorting.stable_sorting}, \decl{Sorting.signed_variation} and
\decl{Sorting.cellwise_variation}. The integer-valued submodular
result follows from \decl{Sorting.literal_bound},
\decl{Sorting.radix_unique}, \decl{Sorting.radix_bound} and
\decl{Sorting.razborov}. The optimization over arbitrary orders
in the real-valued range, Proposition~\ref{prop:approx} and the
general split-loss observation are given in prose.

\subsection{Partitions and continuation charges}

\paragraph{Theorem~\ref{thm:saturation}.}
\decl{Balanced.columnwise_bijection}, \decl{Balanced.Tree.scan_correct},
\decl{Balanced.Tree.mux_select} and \decl{Balanced.layout_resources}
check the column inverses, scan, selection and resource schedule.
Lemma~\ref{lem:mark} corresponds to \decl{Saturation.hits},
\decl{Saturation.reduced_marking} and \decl{Saturation.place_unmarked}.
The normalized law and the small-block argument use
\decl{Partition.normalized_word}, \decl{Saturation.independent_shifts}
and \decl{Partition.small_full}. For Lemma~\ref{lem:collision},
\decl{Occupied.occupied_extension}, \decl{Duality.make_classes},
\decl{Duality.occupied_rank}, \decl{Duality.occupied_fiber},
\decl{Occupied.heavy_unique}, \decl{Occupied.exponential_sum},
\decl{Duality.occupied_collision} and \decl{Partition.middle_bound}
supply the finite rank, exception and collision arguments.
\decl{Saturation.derivative}, \decl{Saturation.large_injective}
and \decl{Partition.large_full} check the recovery implication.
\decl{Partition.catalogue_upper} and \decl{Partition.simultaneous}
give the simultaneous bounds for a common function supplied with
\decl{Partition.LayoutProof}.

The construction of this layout from an arbitrary partition remains
in prose. It identifies the numbered columns and marked slots,
extracts disjoint pivots and adjacent-row maps, instantiates the
translation and transpose systems on occupied coordinates, and ties
the normalized word and free-bit recovery laws to the same padded
multiplexer. The sampling description here is a uniform count of
finite data strings.

\paragraph{Corollary~\ref{cor:weights} and Appendix~\ref{sec:ensemble}.}
The elementary route uses \decl{Continuation.image_rare},
\decl{Continuation.mask_uniform}, \decl{Continuation.mask_pair} and
\decl{Continuation.competitor_rare}. The two cases are checked by
\decl{Continuation.mean_one}, \decl{Continuation.second_moment},
\decl{Continuation.occurrence}, \decl{Continuation.mean_multiplicity},
\decl{Continuation.reciprocal_capture} and
\decl{Continuation.mask_dichotomy}. Weighted aggregation uses
\decl{Continuation.weighted_witness}, \decl{Continuation.weighted_soundness},
\decl{Continuation.ensemble_bound} and
\decl{Continuation.three_exceptions}. The last bound is $7Cn$ under
the stated size and soundness assumptions. The concrete invertible
matrix transport, uniform mask projection, subtraction and competitor
identities are hypotheses of the finite ensemble argument. Their
realization, the sole-contributor case and the shared selection circuit
are proved in the appendix.

\subsection{The joint theorem}

\paragraph{Deterministic part of Theorem~\ref{thm:joint}.}
For Lemma~\ref{lem:summary}, \decl{Linear.local_union},
\decl{Linear.elimination}, \decl{Linear.deletion} and
\decl{Linear.nonlinear_lower} prove the summary lower bound under
the row-weight hypothesis. \decl{Linear.factor_iff_edit},
\decl{Linear.rigidity_spec} and \decl{Linear.rigidity_lower}
relate linear factorization to rowwise editing.
\decl{Ports.restore}, \decl{Ports.cut_summary} and \decl{Ports.cut_lower}
formalize recovery at cut ports. For Lemma~\ref{lem:implementation},
\decl{Balanced.Tree.trie_correct}, \decl{Balanced.Tree.decode_correct},
\decl{Resources.hx}, \decl{Resources.branch_linear},
\decl{Resources.branch_log} and \decl{Resources.fixed_branches}
check component computations and scheduled resource counts.
These are compositional bounds. Assembling the buffered scalar circuit
and interpreting the port schedule as a gate DAG are done here,
without a formally extracted netlist.

\decl{Scan.read_local}, \decl{Scan.frontier_count},
\decl{Scan.frontier_factor}, \decl{Ports.row_bounds},
\decl{Scan.scan_upper} and \decl{Scan.exact_frontier} concern actual
prefix ports. \decl{Scan.three_minima} and \decl{Scan.matching_orders}
give the matching orders for a fixed scan under
\decl{Scan.DyadicDensity} and the stated padding, height and scale
hypotheses. In particular, for row-weight threshold $B$, $n\le AB$,
$2d\le B$, and at most $Pn$ padded leaves, the formal bounds for
each optimum $t$ are $n\le8Atd$ and $td\le16Pn$ in the specified
range. The density and padding constants in Section~\ref{sec:table}
allow fixed $A,P$ after decreasing the scale constant if needed.

\par\endgroup
\paragraph{Probabilistic and analytic steps supplied in prose.}
The following steps establish existence and capture in
Theorem~\ref{thm:joint}. The Lean results above do not establish
their hypotheses probabilistically.
\begin{enumerate}
\item Lemma~\ref{lem:spacing} uses continuous independent marks,
simplex spacings, the beta law, folding and normalization, and the
dyadic rejection sum giving acceptance in each branch.
\item Lemma~\ref{lem:kernel} derives the parity bias and conditional
column law, bounds the small-weight exponential sum, chooses $\delta$
and $L$, pays the conditioning factor and integrates the Gaussian
bound for large weights. The expected kernel estimate for each fixed
submatrix goes beyond the finite transpose identity.
\item Equation~\eqref{eq:inject} and Lemmas~\ref{lem:competitors}
and~\ref{lem:threshold} use uniform address restrictions, offset and
mask conditioning without bias, fresh masks, the overlap equations
and their expected solution count, the witness second moment, and
the contributions from independent branches.
\item Lemma~\ref{lem:joint} uses enlargement and restriction of
tests, random selector avoidance, allocation of independent branches,
pairwise mask constraints, subtraction of collision and Markov
bounds, and uniform representative choices across the original sets.
\item Lemma~\ref{lem:density} and the completion of the theorem use
the exponential moment for row weights, the simultaneous dyadic
density event, its intersection with each request separately, and
averaging to obtain one common finite wiring. The finite averaging
principle \decl{Continuation.weighted_witness} presupposes success
frequencies. It does not derive them for the conditioned scan.
\end{enumerate}

\appendix
\section{An elementary capture proof for partitions}\label{sec:ensemble}

This appendix proves Corollary~\ref{cor:weights} for a partition at
every length, without the conditioned scan. Keep the notation $h,q$
of Section~\ref{sec:partition}. For $n=1$ the unique block has a
single outside assignment, which is always retained. For $n\ge2$
the circuit of Theorem~\ref{thm:saturation} captures every available
charge on blocks outside the exceptional sizes $\{q-2,q-1,q\}$.
Indeed, equality to $M_i$ means all words occur if $b_i<h$,
and every assignment has its own class if $b_i\ge h$.

\begin{proposition}[One exceptional size]\label{prop:ensemble}
For a positive exceptional size $b$ occurring in the partition,
one distribution on linear-size logarithmic-depth DAGs and
representatives captures every individual charge for that size with
probability at least $1/2$.
\end{proposition}
\begin{proof}
Put $N=2^b$, $D'=n-b$. Use all $k$ blocks of size $b$ as address
contributors $x_1,\ldots,x_k\in\F^b$. Other inputs are filler.
As in the column construction, let $P_j=\sum_{i\le j}x_i$,
$A=P_k$ and retain rows $P_1,\ldots,P_{k-1}$. Choose a uniform
invertible $b\times b$ matrix $L$ over $\F$. The $D'$ transformed
data bits $V$ consist of the rows $LP_j$ in order followed by the
unchanged filler. For fixed $L$ this remains an invertible
transformation to $(A,V)$.

Choose an independent uniform bit string $c$ of length $\max(N,D')$.
Use the first $N$ slots of $V$ padded with zeros if necessary, add
the first $N$ bits of $c$ and select the bit indexed by $A$.
The additional mask bits when $D'>N$ serve only in the proof.
If $k=1$ the address is the block itself, while $V$ consists of
independent filler positions. Varying the filler attains every word
when $N<D'$ and distinguishes every assignment when $N\ge D'$.

Suppose $k\ge2$ and fix a contributor $i$. For each outside assignment
there is a unique value $s$ of $x_i$ normalizing $A$ to zero. On
this slice $Ls=H_i V$, where the fixed map $H_i$ adds transformed
rows $i-1$ and $i$, treating rows $0$ and $k$ as zero. It has rank
$b$ since it includes at least one full row. Conversely every $V$
is possible at $A=0$, with the indicated $s$. In particular the
outside assignments correspond bijectively to the normalized $V$'s.

Write $[V]_N$ for truncation or zero padding to length $N$ and
$c_N$ for the first $N$ mask bits. Define $e_L(u)$ to be the
change in slot $u$ when $x_i$ is toggled by $u$. This depends on $L$
and the fixed layout but is independent of the outside vector, by
linearity. As in \eqref{eq:norm} the residual is
\begin{equation}\label{eq:masked}
              T_s Y,\qquad Y=[V]_N+e_L+c_N .
\end{equation}
For each nonzero $v\in\F^b$, $Lv$ is uniform among the $N-1$
nonzero vectors. In fact, for any two such images extend each to a
basis and compose on the left with the invertible map between those
bases. This bijects the corresponding matrix choices.

\paragraph{Words when $N<D'$.}
Fix any desired length-$N$ word $w$. Use a hat to extend length-$N$
words by zeros to $D'$ slots. A sufficient witness at shift $s$ is
the vector
\[
 V_s=\widehat{T_s w}+\widehat{e_L}+c,\qquad H_i V_s=Ls.
\]
The second condition makes the shift correct and the first gives
the required word by \eqref{eq:masked}. Conditional on $L$,
$H_i c$ is uniform on $\F^b$ since $H_i$ is surjective and all its
fibers have equal size. Thus each shift succeeds with probability
$1/N$. For $s\ne s'$, two successes imply
\[
           L(s+s')=H_i(\widehat{T_s w}+\widehat{T_{s'} w}).
\]
Both the correction, even though it may depend on $L$, and the mask
cancel. The prescribed image has probability at most $1/(N-1)$.
Conditional on an eligible $L$, the first mask equation still has
probability $1/N$. The joint probability is at most $1/(N(N-1))$.
For the count $Z$ of successful shifts this yields
$\E Z=1$ and $\E Z^2\le 1+N(N-1)/(N(N-1))=2$. Cauchy--Schwarz
gives $\Pr[Z>0]\ge1/2$.

\paragraph{Assignments when $N\ge D'$.}
Fix any named outside assignment. For each $L$ the mask makes $Y$
in \eqref{eq:masked} uniform, hence independent of $L$. If another
assignment gives the same residual at shift $s+\delta$, its normalized
masked word must be $T_\delta Y$. All $D'$ data bits fit, so this
determines its transformed data $V'$ uniquely for fixed $L,c$.
A zero shift difference recovers the original assignment. At each
nonzero difference subtracting the two consistency equations gives
\[
                 L\delta=H_i[(I+T_\delta)Y]_{D'} .
\]
Here the brackets keep the first $D'$ entries. Given $Y$, this
prescribes a nonzero input's image under an independent uniform
invertible matrix, so the probability is at most $1/(N-1)$.
There is at most one competitor per difference. The class size $K$
therefore has $\E K\le1+(N-1)/(N-1)=2$. Choosing a representative
uniformly in each class retains the named assignment with probability
$\E(1/K)\ge1/\E K\ge1/2$ by convexity. This argument includes
$N=D'$, where a word-occurrence bound by itself would not control
the assignment weights.

\paragraph{Implementation.}
The simultaneous use of $L$ does not require a separate matrix
circuit for each row. Compute all raw prefixes by balanced scans.
Decode the address into $N$ shared indicators. For each retained
row OR the indicators of its visible slots to obtain a row enable.
Use those enables to select the \emph{entire} raw $b$-bit row,
including the invisible part of a partially used row. More explicitly,
for each coordinate OR the enabled raw bits across rows, using zero
if no row is enabled. The row enables cost $O(N)$ in total and the
coordinate selections cost $O(kb)$. Apply $L$ just once to the
selected row by $b$ balanced parities of at most $b$ bits. Grouping
indicators by position within a row selects the requested transformed
bit. Filler and mask bits can be selected directly using the same
indicators. Add the selected mask bit after combining the disjoint
row and filler cases. With $b\le q\le h$, $N\le2n$, $kb\le n$ and
$b^2=O(n)$, this costs $O(n)$ gates. Each of the constantly many
stages has depth $O(\log n)$.
\end{proof}

\begin{proof}[Elementary proof of Corollary~\ref{cor:weights} for partitions]
Let $W_0$ be the available weight outside the exceptional sizes and
let $W_b$ be the weight at each exceptional size present. Let $V_*$
be the best score among the common circuit and all outcomes of
the at most three ensembles, optimizing representatives. Then
$W_0\le V_*$ and $W_b/2\le V_*$ by Proposition~\ref{prop:ensemble}
and linearity of expectation. Hence
\[
                    W_{\rm tot}=W_0+\sum_b W_b\le7V_* .
\]
This proves capture before any soundness requirement. If the score
is bounded by minimum circuit size for every function and each
candidate has size at most $Cn$, then $W_{\rm tot}\le7Cn$.
The constants are independent of the partition, length and weights.
\end{proof}

\clearpage
\bibliographystyle{plainnat}
\bibliography{references}
\end{document}